\documentclass[12pt]{article}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{bookmark}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\Inj}{{\M^{\pitchfork}}}
\newcommand{\Ca}{\mathcal C_{\mathrm{all}}}
\newcommand{\Cd}{\mathcal C_{\mathrm{dec}}}
\newcommand{\Sa}{\mathcal S_{\mathrm{all}}}
\newcommand{\Ss}{\mathcal S_{\mathrm{GSS}}}
\newcommand{\sSet}{\mathsf{sSet}}
\newcommand{\pos}{\operatorname{Pos}}
\newcommand{\pow}{\mathcal P}
\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\epito}{\twoheadrightarrow}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\jet}{\mathsf{E}}
\newcommand{\Ho}{\operatorname{Ho}}
\newcommand{\G}{\mathcal G}
\newcommand{\ND}{N_{\D}}
\newcommand{\cdom}{\mathsf{CD}_{\mathbb N}}
\newcommand{\wsub}{\mathsf{WISC}_{\leq 1}}

\title{Open boxes, excluded middle\\and fibrant replacement in IZF}
\author{Zhenyu Sun}
\date{}
\hypersetup{pdftitle={Open boxes, excluded middle and fibrant replacement in IZF},pdfauthor={Zhenyu Sun}}

\begin{document}
\maketitle

\begin{abstract}
Every chain in a square misses at least one of its four vertices.
We use this fact to construct a single Dedekind cubical set, fibrant for
open boxes with levelwise decidable parameters, whose triangulation unit
admits a homotopy left inverse exactly when excluded middle holds.
In intuitionistic Zermelo--Fraenkel set theory (IZF), allowing all
monomorphisms as box parameters on both sides gives an equivalence of
relative categories without any factorization hypothesis.
Existence of either model structure is equivalent to the following
condition. Each simplicial set $X$ admits a map to a fibrant object
along which every map from $X$ to a fibrant object extends. By
splitting a quasi-idempotent we obtain a new map for which such
extensions are unique up to homotopy.
We give an equivalent size bound and two sufficient conditions for
existence. In a five-world model satisfying one of these conditions,
the resulting homotopy category at the root has seven subterminal
objects up to isomorphism. The constructive Kan--Quillen homotopy
category there has nine.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The two triangles in a triangulated square share a diagonal. Each
triangle sees three vertices. A condition involving all four vertices
may therefore escape detection on both triangles. Can the missing
information be recovered by filling open boxes?

In constructive mathematics the answer depends on the boxes.
A subobject may be given without a decision procedure for membership. We can ask for extension across every such subobject,
or only across those for which membership is decidable in each degree.
The distinction already affects what one can recover from a single square.

Let $B_m=[1]^m$ with its product order. The Dedekind cube category $\D$
has the $B_m$ as objects and all monotone maps as arrows. Write
$\C=\mathsf{Set}^{\D^{\op}}$ and $\sSet=\mathsf{Set}^{\Delta^{\op}}$.
Their intervals are $I=yB_1$ and $J=\Delta[1]$, respectively. For either
interval $D$, an open box has the form
\begin{equation}\label{eq:box}
    (B\times\{e\})\cup(A\times D)\ \into\ B\times D,
    \qquad A\into B,\quad e=0,1.
\end{equation}
We call $A\into B$ the parameter. A fibration has the right lifting
property against all the indicated boxes. For the moment this definition
requires no factorization axiom.

\subsection{Three comparisons}

The chain $[n]$ is a retract of $B_n$. Send $i$ to the vector with its
first $i$ entries equal to one, and take the sum of the coordinates in the
other direction. Thus the inclusion of chains in the idempotent completion
of $\D$ gives adjunctions
\[
  L:\sSet\rightleftarrows\C:T,\qquad
  T:\C\rightleftarrows\sSet:R,\qquad TL\cong TR\cong\id .
\]
Here $T$ is triangulation, $T(yB_m)=NB_m$ for the nerve $N$, and
$(RZ)(B_m)=\sSet(NB_m,Z)$. Restriction to a retract is computed by the
image of its idempotent. This gives the formulas in IZF directly
\cite{sat,sw}. In particular, $T$ preserves limits and colimits,
$TI=J$, and $RJ=I$. The unit in question is $\eta_A:A\to RTA$.

We shall use the following notation. In the first three rows the
cofibrations are the indicated parameters.
\[
\begin{array}{c|l|l}
 &\text{objects}&\text{fibration test}\\ \hline
\Cd&\text{Dedekind cubical sets}&\text{boxes with levelwise decidable parameters}\\
\Ca&\text{Dedekind cubical sets}&\text{boxes with arbitrary monic parameters}\\
\Sa&\text{simplicial sets}&\text{boxes with arbitrary monic parameters}\\
\Ss&\text{simplicial sets}&\text{a simultaneous horn-filling operation}
\end{array}
\]
The last row is the constructive Kan--Quillen model structure of
Gambino, Sattler and Szumi{\l}o \cite{gss}. Its trivial fibrations admit
a simultaneous boundary-filling operation. Its cofibrant objects are the
simplicial sets with decidable degeneracies. We use the numbering of the arXiv version of \cite{gss}.
An operation is one function
assigning a solution to every problem in the indicated set. We impose no
condition on morphisms to preserve a choice of operations.

Buchholtz \cite[slides 9, 11--21]{buch} used induction on finite posets
for the classical comparison and naturality in algebras of fillers to
obstruct a constructive comparison. For the first question below the
obstruction can be read off from one bit. We work in intuitionistic
Zermelo--Fraenkel set theory (IZF), with full Separation and Collection,
and use no choice principle unless indicated. Every proposition can be
represented by a truth value $P\in\Omega=\pow(\one)$. We use $P$ also for
the assertion $*\in P$ and for the associated constant presheaf.

\begin{theorem}\label{thm:intro}
Over IZF the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The law of excluded middle holds.
\item For each fibrant $A$ in $\Cd$, $\eta_A$ admits a left inverse up to
$I$-homotopy.
\item For every map $f$ between fibrant objects of $\Cd$ for which $Tf$
admits a simultaneous boundary-filling operation, $f$ admits a left
inverse up to $I$-homotopy.
\item Every object of $\Ho(\Ss)$ is a retract of $TA$ in $\Ho(\Ss)$ for
some fibrant $A$ of $\Ca$.
\end{enumerate}
It suffices to test \textup{(ii)} on a single fibrant cubical set $A_*$,
\textup{(iii)} on a single map $f_*$, and \textup{(iv)} on a single
Kan complex $Z_*$, all constructed in Section~\ref{sec:logic}.
\end{theorem}

The cubical and simplicial tests have different sources. For decidable boxes, a mark on
the four vertices detects an identification invisible on every chain.
For arbitrary boxes a path defined under $P$ can be extended across
$P\into\one$. The resulting extension property of $TA$ already excludes
some ordinary Kan complexes, even up to retract. Section~\ref{sec:logic}
proves the implications to excluded middle. The converses follow in
Section~\ref{sec:transfer}.

\subsection{Matching the boxes}

What happens if we allow the same parameters on both sides? Write
$[X,Z]$ for maps modulo the equivalence relation generated by interval
homotopy. On $\Ca$ and $\Sa$ define
\begin{equation}\label{eq:weak}
  f:X\to Y\ \in\W
  \quad\Longleftrightarrow\quad
  [Y,Z]\xrightarrow{f^*}[X,Z]\text{ is bijective for every fibrant } Z.
\end{equation}
A subscript $c$ or $s$ distinguishes the two classes. Both adjunctions
give equivalences of relative categories in IZF. In particular $T$
creates weak equivalences, and $\eta_A$ is a homotopy equivalence for
every fibrant $A$ of $\Ca$ (Theorem~\ref{thm:relative}). This comparison
precedes any assertion about fibrant replacement.

By Theorem~\ref{thm:transfer}, either model structure supplies the other.
To decide their existence it suffices to ask for the following elementary
property on the simplicial side. For each $X$ there should be a map
$i:X\to K$ with $K$ fibrant such that
\[
       \sSet(K,Z)\longrightarrow\sSet(X,Z)
       \quad\text{is surjective for each fibrant }Z.
\]
Even uniqueness up to homotopy is absent from this requirement.
For instance, the inclusion of one point in the discrete
two-point set has this extension property, by constant extension.
A discrete object is fibrant since a map into it is constant along
each time edge.
Its two extensions of the chosen point to an endomorphism of the
two-point set are distinct even up to homotopy. In
Theorem~\ref{thm:criterion} we replace $i$ by a map with homotopically
unique extensions, using a splitting of a quasi-idempotent. Equivalently, given $X$, there must be a set $S$ such that every
map from $X$ to a fibrant target factors through some fibrant $K'$
equipped with a simultaneous family of injections $K'_n\into S$.
The bound is fixed before the target is given. The intermediate object
can depend on the map.

Choosing fillers for one given right map and factoring an arbitrary
map are distinct problems. In particular a smallness assumption
behind a constructive factorization argument can have logical
content of its own, as we explain in Section~\ref{sec:smallness}.

We construct the factorizations under either of two additional
principles (Theorem~\ref{thm:sufficient}). The first construction uses
a weakly initial set of covers for each subterminal set. The second
reads a filler at every finite depth and uses the constant domain
principle for the natural numbers to pass from these observations to
an equality of inputs. Even on the terminal object this separation
step implies the limited principle of omniscience
(Proposition~\ref{prop:lpo}).

The constant domain principle holds on the finite frame of
Section~\ref{sec:frame}.
There the comparison with $\Ss$ fails even if one is free to change
functors. The number of subterminal objects up to isomorphism at the
root distinguishes the homotopy categories.

\section{Two tests for excluded middle}\label{sec:logic}

\subsection{A marked square}

Fix $P\in\Omega$ and identify the underlying set of $V=\mathbb F_2^2$
with the vertices of $B_2$. Form the quotient group
\begin{equation}\label{eq:quot}
   G=V/{\sim},\qquad u\sim v\ \Longleftrightarrow\ (u=v)\vee P .
\end{equation}
Equality of classes is exactly this disjunction. In particular we cannot
assume that equality in $G$ is decidable.

View $G$ as a one-object groupoid. An $m$-cube of $C=R(NG)$ is a
function $x:B_m\to G$ with $x(0)=0$. Indeed, the arrows $0\to v$
determine the entire functor, with value $x(w)-x(v)$ on $v\le w$.
Consequently a substitution $g:B_l\to B_m$ acts by
\[
                      x[g](v)=x(gv)-x(g0).
\]
An $m$-cube of $A$ is such an $x$ together with a function
$\lambda:\pos(B_2,B_m)\to\{0,1\}$ subject to
\begin{equation}\label{eq:mark}
\begin{aligned}
  g\text{ constant}&\ \Longrightarrow\ \lambda(g)=0,\\
  \lambda(g)=0&\ \Longrightarrow\
     \exists v,w\in B_2\quad v\ne w\ \land\ x(gv)=x(gw).
\end{aligned}
\end{equation}
Precomposition acts on the marks. Subtracting a common value preserves
a collision, so this defines a presheaf. Write $f:A\to C$ for the map
forgetting the marks. Both objects have one vertex. To lift $K\to C$
to $A$ is to mark the squares of $K$, giving constant squares mark zero
and requiring a collision for each zero. The mark at $g$ on $k$ must
then be the mark of $kg$. The freedom to use mark one even when there
is a collision will be important.

\begin{lemma}\label{lem:marked}
$A$ and $C$ are fibrant in $\Cd$, and $Tf$ has a simultaneous
boundary-filling operation.
\end{lemma}
\begin{proof}
Consider a box with decidable parameter $U\into K$ and starting end $e$.
Write $x_k$ for the function at that end on a cube $k$ of $K$. For a
vertex $w$ of $K$ let $a(w)$ be the value of its time edge, oriented
from $0$ to $1$, if $w\in U$, and zero otherwise. For $(k,t)$ in degree
$m$ of $K\times I$ put
\[
  z(v)=x_k(v)+(t(v)-e)a(kv),\qquad X(v)=z(v)-z(0).
\]
Before normalization, substitution by $g$ gives $z\circ g-x_k(g0)$.
Normalization therefore gives $X[g]$. On the side the vertical
differences in the given $(m+1)$-cube are precisely $a(kv)$, so the
formula recovers that cube. This fills the box in $C$.

Keep every mark already specified. For a square outside the box, use
one if $t$ is nonconstant. When $t$ is the opposite endpoint and some
vertex of $k$ lies in $U$, use one again. In this case a constant $k$
would itself lie in $U$. In the remaining case copy the mark at the
starting end. All four corrections vanish there. These decisions use
only membership in $U$ and the finite time coordinate. They give a
filler in $A$. In particular, the construction did not test whether
an arbitrary square of $K$ is constant.

Restriction to the retract $[n]$ gives the same description with probes
$g:B_2\to[n]$. In a boundary problem for $Tf$ the function $x$ is
already given. A nonsurjective probe factors through a face, so use its
mark on that face. Two choices agree on the intersection. For a
surjective probe use one if $n>0$ and zero if $n=0$. This is a single
rule for all boundary problems.
\end{proof}

Suppose $h:A\to A$ is homotopic to the identity. Then $fh$ and $f$
agree on edges. Indeed, on restricting the homotopy to an edge and
projecting to $C$, the two vertical edges have the same value $b$
because $A$ has one vertex. The horizontal values $u,u'$ satisfy
$u+b=b+u'$. Here we use commutativity of $G$.

Consider the square $z(v)=[v]$ of $C$. Its two maximal chains are
\[
  00\longrightarrow 10\longrightarrow 11,\qquad
  00\longrightarrow 01\longrightarrow 11 .
\]
On either chain a probe from the four-element square must repeat a
vertex, even before passing to $G$. Hence we can put zero on every
probe visible to triangulation. More precisely, define a square
$\xi:NB_2\to TA$ of $RTA$ as follows. On a chain $\alpha:[n]\to B_2$ take
$z\alpha-z(\alpha 0)$ and put every mark equal to zero. Each composite
$\alpha g$ has at most three different values, so \eqref{eq:mark}
holds. The construction commutes with simplicial operators.

If $g$ is a homotopy left inverse of $\eta_A$, put $y=g(\xi)$. If it
is a homotopy left inverse of $f$, put $y=g(z)$ instead. In either case
the edges $0\to v$ of the test square come from edges of $A$ of value
$[v]$ with all marks zero. The edge calculation gives $f(y)=z$.
Under $P$ both test squares are constant and $y$ must be constant.
Conversely, a zero mark at the identity forces two distinct vertices
to have the same class in \eqref{eq:quot}. We have proved
\begin{equation}\label{eq:read}
              P\quad\Longleftrightarrow\quad
              \lambda_y(\id_{B_2})=0 .
\end{equation}
The right side is decidable. This proves that either (ii) or (iii) of
Theorem~\ref{thm:intro} implies (i).

One can test (ii) on the single object
$A_*=\coprod_{P\in\Omega} A_P$, where $A_P$ denotes the marked object
above. In a box the map to the discrete set of labels is constant along
the time coordinate. The starting end therefore partitions the parameter
object into its label fibres. On each fibre use the explicit rule of
Lemma~\ref{lem:marked}. This proves fibrancy without choosing fillers.
Moreover $RT$ preserves this coproduct, since $T$ preserves colimits
and every $NB_m$ is inhabited and connected. A homotopy left inverse
of $\eta_{A_*}$ preserves the label on vertices, where the unit is an
isomorphism. Hence it preserves the label on every cube. The homotopy
also preserves labels, so restriction gives the required left inverse on
each summand. No equality test on $\Omega$ is involved.

For (iii) take the single map
\[
   f_*=\coprod_{P\in\Omega} f_P:A_*\longrightarrow
                 \coprod_{P\in\Omega} C_P .
\]
The codomain is fibrant by the same construction. In each boundary
problem for $Tf_*$ the bottom simplex specifies a summand, even in
degree zero. The given boundary lies there, and the rule from
Lemma~\ref{lem:marked} supplies simultaneous fillers. A homotopy left
inverse again preserves labels on vertices and restricts to each
summand.

The same obstruction applies if one first forgets degeneracies. For the
forgetful functor $U$ to semisimplicial sets with right adjoint $U_*$,
the comparison map factors as $A\to RTA\to RU_*UTA$. A homotopy left
inverse of the composite gives one for $\eta_A$.

\subsection{Extending a path given under a proposition}

We now allow all monomorphisms on the cubical side. Let
$Q=\one\amalg_P\one$ and denote the quotient map by $q:2\epito Q$.
Consider the simplicial map
\[
  H=\one\amalg_{P\times\{0\}}(P\times J)
        \amalg_{P\times\{1\}}\one
        \xrightarrow{\ u\ }\disc Q .
\]
It identifies the endpoints of the edge whenever the edge is present.
Both objects are cofibrant in $\Ss$ \cite[Corollary~1.4.5]{gss}. Indeed,
$H_n=2\amalg(P\times\operatorname{Sur}_{\Delta}([n],[1]))$ and this
description decides degeneracy by inspection of the finite operator.

For a fibrant $A$ of $\Ca$, $TA$ is a Kan complex
(Lemma~\ref{lem:preserve} below). We claim that
\begin{equation}\label{eq:surj}
     [\disc Q,TA]\xrightarrow{u^*}[H,TA]\quad\text{is surjective}.
\end{equation}
A map on $H$ specifies vertices $a,b$ and a path $\gamma$ from $a$ to
$b$ under $P$. Edges of $TA$ are edges of $A$. Fill the box for
$P\into\one$ with starting point $a$ to extend $\gamma$ to a path
$\Gamma:I\to A$. Now $\Gamma(1)$ and $b$ agree under $P$ and so define
a map on $\disc Q$. To obtain the homotopy, move the first vertex along
$\Gamma(s)$ and keep the second fixed. On the edge take
$\gamma(\max(t,s))$. Triangulation carries $P\times I^2$ to $P\times J^2$,
and these maps agree at both endpoints of the edge.

The standard cylinder on either cofibrant source has a cofibration
as its two-end inclusion and a trivial cofibration at each end
\cite[Propositions~1.3.1 and~1.3.3]{gss}. With $TA$ fibrant,
the homotopy class theorem for model categories therefore identifies
\eqref{eq:surj} with a statement in $\Ho(\Ss)$.
The assertion passes to any retract of $TA$ there. Let $Z_P$ be the
\v{C}ech nerve of $q$, with $n$-simplices the $(n+1)$-tuples of binary
vertices having the same image in $Q$. It is Kan. Repeat the given
vertex in dimension one and use the prescribed vertices in higher
dimensions. In dimension two the two given edges suffice by transitivity.
The map $H\to Z_P$ taking the vertices to $0,1$ would, by
\eqref{eq:surj}, factor up to homotopy through $\disc Q$. Projection to
$\disc Q$ turns that homotopy into equality, giving $s:Q\to 2$ with
$qsq=q$. Thus $qs=\id$ and
\[
                 P\ \Longleftrightarrow\ s(q0)=s(q1).
\]
This proves (iv) implies (i). It suffices here to use
$Z_*=\coprod_{P\in\Omega} Z_P$. Horns are inhabited and connected and
the preceding fillers are uniform in $P$, so $Z_*$ is Kan. Apply
\eqref{eq:surj} to the map into the $P$-summand. Its homotopy has
constant label $P$, and the resulting map on $\disc Q$ has label $P$
since $q$ is onto. It therefore takes values in $Z_P$, as required.

\section{Lifting before factorization}\label{sec:lifts}

Let $\M$ be the monomorphisms on either side, $\F$ the fibrations for
all parameters, and put
\[
     \Inj=\{p\mid i\pitchfork p\text{ for every }i\in\M\},\qquad \A={}^{\pitchfork}\F .
\]
The symbol $\pitchfork$ denotes existence of diagonal fillers. We use
nonfunctorial factorizations in the model axioms. Statements about
classes can be read using the displayed defining formulas.
Even in a putative model structure on $\Cd$ one need not quantify over
classes of weak equivalences. With the cofibrations and fibrations
fixed, a weak equivalence must be, and can only be, a composite
of a map lifting on the left against the fibrations followed by one
lifting on the right against the cofibrations. Factorization and
two out of three give this description. We use the adjoint-map
criterion for Quillen equivalences on cofibrant sources and fibrant
targets.

\subsection{The first factorization and the path argument}

For any $X\to Y$ take the partial map classifier in the slice over $Y$.
At a representable $B$ it consists of $b:B\to Y$, a subobject $S$ of
$B$, and a lift of $b|_S$ to $X$. Taking the full domain gives
\[
                     X\into P_YX\longrightarrow Y.
\]
The second map lies in $\Inj$. A partial map on a subobject extends
as a partial map by keeping its domain. The retract argument gives the
weak factorization system $(\M,\Inj)$. In particular $\A\subseteq\M$.
Every map in $\Inj$ has a section, and lifting against the inclusion of
the two ends of a cylinder gives the other inverse identity up to
homotopy. Thus $\Inj\subseteq\F\cap\W$.

For $p:E\to B$ and $i:A\into C$ write
\[
     p^{\widehat i}:E^C\longrightarrow E^A\times_{B^A}B^C .
\]
If $p\in\F$ then $p^{\widehat i}\in\F$. Transposition replaces a box
parameter $U\into V$ by the monomorphism
$(U\times C)\cup(V\times A)\into V\times C$. For $i$ the inclusion of
one endpoint, $p^{\widehat i}\in\Inj$. Both assertions hold in slices,
with interval the pullback of the given interval.

For $K$ fibrant, the endpoint pair $K^D\to K^2$ is a fibration.
Homotopies into $K$ can be reversed and composed by filling a square
with three prescribed edges, so a single homotopy suffices. A map in
$\A$ lifts against both $K\to\one$ and the endpoint pair. These lifts
give surjectivity and injectivity in \eqref{eq:weak}. We have obtained
$\A\subseteq\M\cap\W$.

\begin{lemma}\label{lem:inj}
A fibration $p:E\to B$ between fibrant objects which is a homotopy
equivalence belongs to $\Inj$.
\end{lemma}
\begin{proof}
Lift a homotopy from the composite of $p$ with a homotopy inverse to
$\id_B$ to make the inverse a section $s$. Choose $H:\id_E\simeq sp$.
We need this homotopy to be vertical over $B$. On $E\times D_t\times D_r$
take the base map $pH(x,t)$, with lifts $H(x,t)$ and $spH(x,t)$ at
$r=0,1$ and the common value $spx$ at $t=1$. The edge $t=0$ of a
filler is a vertical homotopy from $x$ to $spx$. In a lifting problem
against a monomorphism, use $s$ on the whole domain and lift this last
homotopy backwards to correct the restriction to the subobject.
\end{proof}

\begin{lemma}\label{lem:cancel}
If $q$ and $qp$ lie in $\Inj$ and $p\in\F$, then $p\in\Inj$.
\end{lemma}
\begin{proof}
For a square against $A\into C$ first lift against $qp$. Its image under
$p$ agrees with the required base map on $A$ and after applying $q$.
Lift against $q$ on the union of $C\times\partial D$ and $A\times D$
inside $C\times D$ to join the maps relative to $A$. Lift this homotopy
against $p$ with the given constant side. Its endpoint solves the square.
\end{proof}

\subsection{A horn with a prescribed solution}

In a relative skeleton, a simplex may already have been attached without
our being able to decide that it has. A filler must then return the
old solution exactly. For $n\ge1$, $0\le k\le n$ and $P\in\Omega$ set
\begin{equation}\label{eq:partial}
 j_{n,k,P}:J(n,k,P)=\Lambda^k[n]\cup(P\times\Delta[n])\into\Delta[n].
\end{equation}
A square for this inclusion is a horn problem with a solution prescribed
under $P$. We refer to these inclusions as partial horns.

\begin{lemma}\label{lem:partial}
A simplicial map belongs to $\F$ if and only if it has a single
operation solving all squares for \eqref{eq:partial}. Likewise, it
belongs to $\Inj$ if and only if it has such an operation for boundaries
with a prescribed solution, including $n=0$. No naturality of the
operation is required.
\end{lemma}
\begin{proof}
The order homotopies
$\mathrm{const}_k\le\max(-,k)\ge\id_{[n]}$ preserve $J(n,k,P)$.
Indeed the only vertex they can add to the image of a simplex is $k$.
Start with the given lift at vertex $k$. Transport it along the two
homotopies, keeping the prescribed side by precomposition. This takes
two box lifts. Taking the coproduct of the set of all problems before
lifting gives the operation. For boundaries a single lift against the
coproduct of the monomorphisms suffices.

Conversely let $U\into K$ be any monomorphism, $K^{(-1)}=U$, and let
$K^{(n)}$ be generated by $U$ and the simplices of dimension at most
$n$. With $B=K_n$ and $D=K^{(n-1)}_n$ there is a pushout
\begin{equation}\label{eq:skel}
\begin{tikzcd}[column sep=2.5em]
 (B\times\partial\Delta[n])\cup(D\times\Delta[n])
    \arrow[r]\arrow[d,hook]& K^{(n-1)}\arrow[d,hook]\\
 B\times\Delta[n]\arrow[r]& K^{(n)} .
\end{tikzcd}
\end{equation}
Here $B,D$ are discrete. A nonsurjective $\alpha:[m]\to[n]$ lands
in the boundary. For $\alpha$ surjective, $x\alpha$ is old exactly
when $x$ is old, by a section. Suppose $x\alpha=y\beta$ with $\alpha$
and $\beta$ surjective and different. Choose an index $i$ of disagreement
and a section $s$ of $\alpha$ through $i$. Then $\beta s$ is a nonidentity
monotone endomorphism of $[n]$, hence nonsurjective. Thus
$x=y\beta s\in D$, and $y\in D$ as well. Equal surjections give $x=y$.
This accounts for every identification in \eqref{eq:skel}.

For each $x\in B$ use $P=(x\in D)$. The boundary operation now extends
a lift from each stage to the next. For a box we have to do this on
the prism $\Delta[n]\times J$. Its maximal simplices have vertices
\[
             0^0,\ldots,a^0,a^1,\ldots,n^1,\qquad 0\le a\le n .
\]
Starting at time zero attach them in order $n,\ldots,0$. The missing
face deletes $a^0$. Starting at time one use the opposite order and
delete $a^1$. Indeed, deleting any other vertex than the two at $a$
lands on the side, and the other diagonal face lies on the starting
end or in the preceding simplex. The missing face and the top simplex
are new, except that under $P$ the entire prism is given. This is
precisely \eqref{eq:partial} in dimension $n+1$, including the prism on
a vertex. The resulting fillers agree on the upper left corner of
\eqref{eq:skel}. Recursion on $n$ gives a lift on the union without
ever testing $x\in D$.
\end{proof}

\subsection{Transporting and reflecting lifts}

\begin{lemma}\label{lem:preserve}
$T$ and $R$ preserve $\F$ and $\Inj$ for arbitrary parameters.
Moreover, $T$ carries a fibration of $\Cd$ to a Kan fibration in $\Ss$.
\end{lemma}
\begin{proof}
For $R$ use adjunction and the fact that $T$ preserves monomorphisms
and boxes. For $T$ put $D_n=L\Delta[n]=\ND([n])$, where
$\ND(Q)(B_m)=\pos(B_m,Q)$. The image under $L$ of the boundary
consists of the nonsurjective maps into $[n]$. The image of the horn
consists of the maps missing some $i\ne k$. Indeed, taking the colimit
of the faces identifies two representatives on their common face.
The same description applies with $P\times D_n$ adjoined, by taking
the pushout along $P$ copies of the inclusion.

Transpose the lifting squares and use the two order homotopies of
Lemma~\ref{lem:partial}, now with time $I$. Taking a coproduct first
again supplies simultaneous solutions. For $\Cd$ take $P=\varnothing$.
Membership in the cubical horn is then decidable, so this gives the
ordinary horn operation. For the boundary assertion use a single
coproduct of monomorphisms. Lemma~\ref{lem:partial} proves the claims.
\end{proof}

The reverse implication for trivial fibrations uses a different
argument. We include the constructive part of the bounded-family
argument of \cite[Theorem~4.2]{sunzf} to make clear where the assumption on
parameters enters.

\begin{lemma}\label{lem:reflection}
Let $p:E\to Y$ belong to $\F_c$. If $Tp$ admits a simultaneous
boundary-filling operation, then $p\in\M_c^{\pitchfork}$.
\end{lemma}
\begin{proof}
First fix an operation for boxes of $p$. For each end $e$, form a
presheaf of problems at $yB_m$ with parameter a sieve $S\subseteq yB_m$,
including the bottom map and the given lift on the box. Substitution
pulls back $S$ and restricts the data. Inside this presheaf take the
subobject where the sieve is full. Evaluation defines a box with this
parameter. A lift solves every box at $e$ by pullback, since an element
$k$ of a parameter object $K$ takes the side $U$ to the sieve $k^{-1}U$.
This sieve is full exactly when $k$ belongs to $U$, by evaluation
at the identity, so the prescribed side is recovered exactly.
We retain just these two universal lifts throughout the proof.

Write $\G(K)$ for the data of a boundary operation for $T(p^K)$.
It solves all problems for $p$ with left side
\[
       S_n\times K\into D_n\times K,\qquad S_n=L\partial\Delta[n].
\]
We describe constructions on the data, so that they can be iterated.
For a discrete $K$ use the operation for $Tp$ coordinatewise. If
$\id_K$ is joined to a map factoring through a discrete object by one
homotopy, transport a solution from that end by the fixed box operation.

Given $A\into C$ and $\G(A),\G(C)$ one can retain a prescribed
solution on $A$. First solve on $C$. Join its restriction to the desired
solution by filling the whole boundary of $\Delta[n]\times J$ against
$T(p^A)$, with constant side and base. Its finitely many nondegenerate simplices outside the boundary
can be attached simultaneously within each dimension, in increasing
order of dimension. Lift this homotopy, keeping the
boundary fixed, against
\[
 T(E^C)\longrightarrow T(E^A)\times_{T(Y^A)}T(Y^C).
\]
This is the image of $p^{\widehat i}$, for $i:A\into C$. Its horn
operations are obtained by transposition from the fixed box operation
of $p$, as in Lemma~\ref{lem:preserve}. The prism construction gives
the required lift. Taking the endpoint gives a relative solution.
Consequently $\G$ passes to pushouts $C\amalg_A B$ along monomorphisms
$A\into C$, by solving on $B$ first, and to increasing unions with a
given sequence of operations.

For one finite poset the following reduction and the sliding
identity are due to Buchholtz \cite[slides 12--16]{buch}. We need
the version of \cite[Section~4]{sunzf} in which the poset varies
and the quotient can identify different labels. Consider a presentation
$S\subseteq\coprod_{i\in H}\ND(Q_i)$, $q:S\epito X$ in which the
underlying sets of the posets $Q_i$ are each in bijection with some
finite ordinal of size at most $d$. We construct $\G(X)$ by induction
on $d$, starting with the empty family of elements at $d=0$. Call a
representative $(i,u)$ full when $u:B_m\to Q_i$ is onto. This test is
decidable without a simultaneous enumeration. The nonfull part $P$
is covered by the pieces omitting a specified vertex of $Q_i$, indexed
by all pairs $(i,a)$ with $a\in Q_i$. Hence every given subquotient of
$P$ has a presentation with bound $d-1$, obtained by inverse image.

Let $U$ be generated by the full representatives. Quotient $U$ by the
presheaf equivalence relation generated by pairs of full representatives
with equal $q$-image, and write $r:U\to C$ and $v:C\to X$ for the
resulting maps. Each occurring $Q_i$ has a least element $u(0)$,
independent of the full $u$. The homotopy from this element to the
identity sends a restriction $ug$ at time $t$ to
\[
                       u(g\wedge t),
\]
with the meet taken in every coordinate. It is well defined on $ug$,
since at each vertex the result is either the least element or the
old value. Related full representatives restricted by the same $g$
remain related after the common substitution $g\wedge t$, even across
different labels. The image at time zero consists precisely of the constant
cubes on the images of the least elements. Restriction to any
vertex recovers the corresponding point. Thus the image is discrete,
and the homotopy fixes it. This subset need not contain all the
vertices of $C$, as the identity quotient of an interval shows. The same holds for the subobject $K$ generated by images of
full representatives whose $q$-images lie in $B=q(P)$.

Put $D=r(U\cap P)$. Then
\[
         A=v^{-1}B=D\cup K,\qquad X\cong C\amalg_A B.
\]
For the first equality test fullness of a representative. For the
second, send full representatives into $C$ and nonfull ones into $B$.
Two representatives of the same element agree there by the defining
relation, by equality in $B$, or by the identification along $A$.
A restriction losing fullness uses the same identification. This
defines the inverse on the quotient without deciding membership in $B$.
Induction supplies $\G$ on $B,D,D\cap K$. Two pushouts now give
$\G(A)$ and $\G(X)$.

Finally each $X$ is the increasing union of the images of
$\disc(X(B_m))\times yB_m\to X$. The projections of cubes have sections,
and every cube occurs in its own degree. At stage $m$ the presentation
has bound $2^m$. Taking the three recursive inputs $B,D,D\cap K$
in that order, the computation is on a finite tree of depth at most
$2^m$. With the operations fixed at the outset, the prescription is
single-valued in $m$, so Replacement gives the sequence of operations. Apply relative extension to any
monomorphism in dimension zero, where $S_0$ is empty and $D_0=\one$.
\end{proof}

\section{Comparison and transfer}\label{sec:transfer}

\subsection{A relative path object}

Let $p:E\to Y$ lie in $\F_c$. Its unit over $Y$ has target
$D=Y\times_{RTY}RTE$. Factor $u=(p,\eta_E):E\to D$ using paths in the
fibres of $D\to Y$,
\[
   V=D^I\times_{Y^I}Y,\qquad
   E\xrightarrow{j} P=E\times_{u,D,\ev_0}V
   \xrightarrow{r=\ev_1\operatorname{pr}_V}D ,
\]
where $j$ inserts constant paths. The map $D\to Y$ is a fibration by
Lemma~\ref{lem:preserve}. The endpoint pair $V\to D\times_YD$ is a
fibration in the slice. Pulling it back to $E\times_Y D$ and then
projecting to $D$ gives $r\in\F_c$.

The advantage of the path construction is that we only need to compute
exponentials of objects in the image of $R$. By adjunction and
preservation of products by $T$, $(RZ)^K\cong R(Z^{TK})$.
More explicitly,
$D^I\cong Y^I\times_{(RTY)^I}(RTE)^I$. Pulling back along the
constant paths $Y\to Y^I$ removes $Y^I$ before applying $T$.
Since $Tu$ is invertible, we obtain
\[
 TP\cong TV\cong (TE)^J\times_{(TY)^J}TY .
\]
Under this identification $Tr$ evaluates at the final endpoint. It is
in $\M_s^{\pitchfork}$ by transposing boxes for $Tp$. In particular it
has a boundary operation. Lemma~\ref{lem:reflection} gives
$r\in\M_c^{\pitchfork}$.

Take a section $s$ of $r$ and put $g=\operatorname{pr}_E s$. The
path component gives $ug\simeq\id_D$ over $Y$. The maps $su,j:E\to P$
have equal composite with $r$. Lift against $E\times\partial I\into
E\times I$ over the constant homotopy of $u$, then project to $E$.
Thus $gu\simeq\id_E$ over $Y$.

\begin{theorem}\label{thm:relative}
If $A$ is fibrant in $\Ca$, $\eta_A:A\to RTA$ is a homotopy equivalence.
For every cubical map $v$ one has $v\in\W_c$ exactly when $Tv\in\W_s$.
Both adjunctions give equivalences of relative categories.
\end{theorem}
\begin{proof}
Take $Y=\one$ in the preceding argument. For a fibrant simplicial $Z$
the adjunction on cylinders gives
$[K,RZ]_I\cong[TK,Z]_J$. Every cubical fibrant target is homotopy
equivalent to one of this form, which proves the assertion about
$\W_c$. Now $TL\cong TR\cong\id$ shows that $L,T,R$ preserve weak
equivalences and that all units and counits have weak equivalences as
components. This is the asserted relative equivalence. It gives inverse
equivalences after localization wherever the localizations are formed.
\end{proof}

\subsection{Which factorization is missing?}

\begin{theorem}\label{thm:transfer}
With weak equivalences \eqref{eq:weak}, $\Ca$ admits the specified
model structure if and only if $\Sa$ does. In this case both adjunctions
are Quillen equivalences.
\end{theorem}
\begin{proof}
Given the cubical model structure, factor $Rf$ in both ways and apply
$T$. Lemma~\ref{lem:preserve} and Theorem~\ref{thm:relative} give the
required factorizations of $f$. For a lifting problem with a monic weak equivalence on the left and
a fibration on the right, apply $R$, lift, and return by $T$. The same argument works for a monomorphism
against a fibration which is a weak equivalence. The remaining closure
properties follow directly from the definitions.

Conversely suppose the simplicial model exists. The preceding results
and Lemma~\ref{lem:reflection} give $\F_c\cap\W_c=\M_c^{\pitchfork}$.
To lift $i:A\into C$ in $\W_c$ against $p:E\to Y$ in $\F_c$, first
lift $Ti$ against $Tp$. By adjunction this gives $C\to D$ for the
relative path construction, restricting on $A$ to the given map into
$E$ followed by $u$. Lift against $r$ with the prescribed constant paths
on $A$ and project to $E$. In particular this argument only needs the
simplicial lifting property for $Ti$ against $Tp$.

The first factorization exists by the partial map classifier. For the
second, factor $Tf$ for $f:X\to Y$ as a trivial cofibration $k:TX\to Z$
followed by a fibration $Z\to TY$. Apply the first cubical factorization
to $X\longrightarrow Y\times_{RTY}RZ$. This map becomes $k$ after
applying $T$. Its monic factor is therefore a weak equivalence by
two-out-of-three. The other factor followed by projection to $Y$ is a
fibration. This proves the model axioms.

The functor $T$ preserves both kinds of cofibrations and both kinds of
fibrations. For maps $LX\to Y$ and $Y\to RX$, applying $T$ gives the
adjoint maps up to the displayed isomorphisms. Theorem~\ref{thm:relative}
therefore gives both Quillen equivalences.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:intro}]
With excluded middle $\Ca=\Cd$. In $\Ss$ all monomorphisms are then
cofibrations \cite[Proposition 1.4.4 and Theorem 2.6.5]{gss}, and the
ordinary horn operation supplies the operation of Lemma~\ref{lem:partial}
by deciding $P$. Thus the fibrations are precisely those of $\Sa$.
In these structures the usual interval cylinder computes homotopy
into fibrant targets. Indeed the
two-end inclusion is a cofibration and the inclusion of one end is a
trivial cofibration by the box condition. Testing against fibrant
targets therefore recovers the model weak equivalences by Yoneda.
Theorems~\ref{thm:relative} and \ref{thm:transfer} now give (ii).
In (iii) $Tf$ is a trivial fibration, so $f$ is a weak equivalence
between cofibrant fibrant objects, hence a homotopy equivalence.
Finally any Kan replacement $Z$ is isomorphic to $TRZ$ and $RZ$ is
fibrant, giving (iv).
\end{proof}

\begin{corollary}\label{cor:quillen}
For either $\Cd$ or $\Ca$, existence of a model structure with the
indicated cofibrations and fibrations making $L\dashv T$ a Quillen
equivalence with $\Ss$ is equivalent over IZF to excluded middle.
The same holds for $T\dashv R$.
\end{corollary}
\begin{proof}
Assume $L\dashv T$ is a Quillen equivalence. For $\Cd$, let
$f:A\to C$ be as in Theorem~\ref{thm:intro}(iii). Take one cofibrant
replacement $Q\to TA$ in $\Ss$. Both this map and its composite with
$Tf$ are weak equivalences. Their adjoints $LQ\to A$ and $LQ\to C$
are weak equivalences by the adjoint-map criterion. Thus $f$ is one
by two out of three. Between cofibrant fibrant objects it has a
homotopy inverse, computed with the interval cylinder as above.
For $\Ca$, given $Z$ take a cofibrant replacement $Q\to Z$ in $\Ss$
and a fibrant replacement $LQ\to A$ in $\Ca$. Its adjoint $Q\to TA$
is a weak equivalence, giving an isomorphism from $Z$ to $TA$ in
$\Ho(\Ss)$ and hence (iv). These arguments use replacements for
the indicated objects only.

In the other direction, if $T$ is
left Quillen, then every $TLX\cong X$ is cofibrant. In the nerve
$\jet(Q)_n=Q^{n+1}$ of the indiscrete groupoid on $Q=\one\amalg_P\one$,
the edge $(q0,q1)$ is degenerate exactly under $P$. Decidability of
degeneracy gives excluded middle. The converses were proved above.
\end{proof}

\section{A fibrant classifier for a given fibration}\label{sec:classifier}

The comparison reduces the existence question to simplicial sets. Here and
in the next sections $\M,\F,\A,\W$ refer to $\Sa$. A weak equivalence
is tested by maps to fibrant
\emph{objects}. A left lifting property against $\F$ involves families
over arbitrary bases. To pass from one test to the other it suffices to
find, for each fibration $p$, a cartesian square
\begin{equation}\label{eq:classifying}
\begin{tikzcd}
E \arrow[r]\arrow[d,"p"'] & \widetilde U\arrow[d,"\pi"]\\
B \arrow[r] & U
\end{tikzcd}
\end{equation}
in which $\pi$ is a fibration and $U$ is fibrant. The base $B$ need have
no such property. The code set and the classifier will depend on
$p$. We require neither univalence nor closure of codes under type
constructors. We first explain why the square is useful.

\begin{theorem}\label{thm:lifting}
In IZF the simplicial classes satisfy
\[
  \M\cap\W=\A,\qquad \F\cap\W=\Inj .
\]
\end{theorem}

\begin{proof}[Proof assuming \eqref{eq:classifying}]
Let $i:A\into C$ lie in $\W$ and let $K$ be fibrant. Then
$K^i:K^C\to K^A$ is a fibration between fibrant objects. Its action on
homotopy classes of maps out of $T$ identifies with
\[
 [C,K^T]\longrightarrow [A,K^T].
\]
This is a bijection since $K^T$ is fibrant. Taking $T$ successively equal
to the target and the source of $K^i$ gives a homotopy inverse. Hence
$K^i\in\Inj$ by Lemma~\ref{lem:inj}.

Apply this observation twice in the diagram
\[
 \widetilde U^C \xrightarrow{\pi^{\widehat i}}
 \widetilde U^A\times_{U^A}U^C \longrightarrow \widetilde U^A .
\]
The composite belongs to $\Inj$, as does the second map, a pullback of
$U^i$. The first map is a fibration and therefore lies in $\Inj$ by
Lemma~\ref{lem:cancel}. A section of this map gives lifts against $\pi$,
hence against $p$ by pullback. This proves $\M\cap\W\subseteq\A$.
The reverse inclusion was proved in Section~\ref{sec:lifts}.

Finally, factor $p\in\F\cap\W$ through the partial map classifier as
$p=di$, with $i$ monic and $d\in\Inj$. Since $d$ is a homotopy equivalence,
$i$ is in $\M\cap\W$ and thus in $\A$. A lift against $p$ exhibits $p$
as a retract of $d$. This gives the second equality since
$\Inj\subseteq\F\cap\W$.
\end{proof}

\subsection{Codes that extend strictly}

A classifying map on a subobject specifies actual sets of elements and
actual fillers. If membership in the subobject is undecided, one cannot
recode a family by cases. We need an embedding of each fibre that agrees
exactly with a prescribed partial embedding.

For the given $p:E\to B$, let $W$ be the set of
finite words on a tagged alphabet containing the elements of every $E_n$,
truth values, simplicial operators and finitely many delimiters. Use the set of codes
\[
 \mathcal K=\{u:\Omega\times W\to\Omega\mid
       \forall \alpha,w\ (\alpha\Rightarrow u(\alpha,w))\}.
\]
We embed $\mathcal K$ into $\pow(W)$ by recording the true coordinates
as words with prefix $\alpha$. We can also record a code together with
a partial family of codes indexed by simplicial operators. Use distinct
tags for the first code, the domain of the family, and its true coordinates
prefixed by the appropriate operator. Including the domain allows us to
recover a partial family without a decision procedure for its domain.

\begin{lemma}\label{lem:strictcodes}
Suppose $c:D\into\pow(W)$ and that under a proposition $P$ we are given
an embedding $j:D\into\mathcal K$. Then there is an embedding
$e:D\into\mathcal K$ which equals $j$ under $P$.
\end{lemma}

\begin{proof}
Write $j_t$ for the given embedding with $t\in P$. Set
\[
 e(d)(\alpha,w)=
 \bigl(\forall t\in P\ j_t(d)(\alpha,w)\bigr)
 \ \wedge\ \bigl(\alpha\vee P\vee w\in c(d)\bigr).
\]
This is true under $\alpha$, and under $P$ it gives the prescribed code.
If $e(d)=e(d')$, then $P$ implies $d=d'$. Now use the coordinate
$\alpha=P$. The first conjunct is true at this coordinate, so
\[
   P\vee w\in c(d)\quad\Longleftrightarrow\quad P\vee w\in c(d').
\]
Given $w\in c(d)$, either disjunct on the right gives $w\in c(d')$.
The converse follows in the same way, and the injectivity of $c$ gives
$d=d'$.
\end{proof}

Define $U_n$ to consist of families over $\Delta[n]$ with the following
data. For each $b:[m]\to[n]$ there is a set $D_b\subseteq\mathcal K$,
with functorial restrictions $D_b\to D_{b\alpha}$. For each such $b$
there are specified solutions of all the problems \eqref{eq:partial}
over $b$, in dimension $m$. These data form a set. Precomposition gives
the simplicial operators of $U$. An element of $\widetilde U_n$ is a
family together with an element of $D_{\id_{[n]}}$. Under substitution
along $b$ this element restricts to its image in $D_b$.

A map $T\to U$ specifies just such a family over $T$. Read the data at
the identity of each simplex of $T$. Conversely, on each simplex take
the data of all its restrictions. These procedures are inverse because
the family and its operations are indexed by the base simplices.
In particular, the specified solutions make $\pi:\widetilde U\to U$ a fibration by
Lemma~\ref{lem:partial}. For $p$ fix one operation from that lemma.
Each of its fibres embeds in $\pow(W)$ by using single-letter words and
singletons. Apply Lemma~\ref{lem:strictcodes} with $P=\bot$ and transport
the restrictions and solutions. This gives \eqref{eq:classifying}.
It remains to establish the fibrancy of $U$.

\subsection{Extending a family across a partial horn}

\begin{proposition}\label{prop:classifying}
The simplicial sets $U$ and $\widetilde U$ are fibrant.
\end{proposition}

\begin{proof}
Take the coproduct $i:S\into C$ of the inclusions \eqref{eq:partial}
indexed by all their maps to $U$ on the domain. We must extend the
corresponding family $E'\to S$ to $C$, with its codes and fillers.
Over each summand $\Delta[n]$ of $C$, take the product with the fibre
of $E'$ at the horn vertex $k$. This gives a fibration $Y\to C$ since
the given operations restrict to those fibres. Write $D=i^*Y$.
The passage from this product to the desired family is an instance of
the gluing argument of \cite[Proposition~5.1]{sattler-extension}.
We give the construction, keeping track of which lifting properties
it uses.

\smallskip
\noindent\emph{Comparison over $S$.}
The two homotopies through $\max(-,k)$ on each summand join the identity
of $S$ to the map constant at $k$ on that summand. For either homotopy
$h:S\times J\to S$ take $\Pi_{\mathrm{pr}_S}h^*E'$. Evaluation at either
endpoint has the right lifting property against all monomorphisms, since
the transpose of a lifting problem is an open box for $E'\to S$. Pulling
the two objects back over their common endpoint gives a span over $S$
\[
              E'\xleftarrow{u}H\xrightarrow{v}D,\qquad u,v\in\Inj.
\]
Choose a section $s$ of $u$ and put $f=vs$. For a map $a:L\to D$ use
the mapping path object in the slice over $S$,
\[
 M_a=L\times_{a,D,\ev_0}D^J,\qquad
 q_a:M_a\longrightarrow D,\qquad (x,\lambda)\longmapsto\lambda(1).
\]
Here paths in a slice have constant image in the base.
For $q_v$ the projection to $D^J$ is a pullback of $v$, and evaluation
at the final endpoint belongs to $\Inj$ since $D\to S$ is a fibration.
Thus $q_v\in\Inj$. We claim that $q_f$ is its retract. The section $s$ gives
$M_f\to M_v$. For the retraction take a homotopy $\id_H\simeq su$
over $E'$ stationary on $s(E')$, using the lifting property of $u$
against the union of the ends with $s(E')\times J$. For $(z,\lambda)$
in $M_v$, move the initial point of $\lambda$ along the image of this
homotopy under $v$, holding its final point fixed. The fibration
$D^J\to D\times_S D$ permits this lift, keeping the entire path
unchanged over $s(E')$. The resulting path starts at $f(uz)$, as needed.
Consequently $q_f\in\Inj$.

\smallskip
\noindent\emph{Gluing over $C$.}
Form
\[
 Z=Y\times_{\Pi_iD}\Pi_i E',\qquad g:Z\longrightarrow Y ,
\]
using the unit and $\Pi_i f$. Since $i$ is monic, $i^*\Pi_i$ is naturally
isomorphic to the identity and $i^*g$ identifies with $f$. For mapping
paths in the slice over $C$ there is a factorization
\begin{equation}\label{eq:gluepaths}
 M_g\longrightarrow Y\times_{\Pi_i D}\Pi_i M_f
       \longrightarrow Y .
\end{equation}
The second arrow is the pullback of $\Pi_i q_f$ and belongs to $\Inj$
because $i^*$ preserves monomorphisms. The first arrow retains the
endpoint of the path and the full data over $S$. To lift against a
monomorphism $A\into B'$ over $C$, we need a path in $Y$ over $B'$.
Its endpoint is given everywhere and the path itself is given on
$A\cup(B'\times_C S)$. This is an open box for $Y\to C$. Its initial
point, together with the prescribed data over $S$, gives the point of
$Z$. Thus both arrows of \eqref{eq:gluepaths} belong to $\Inj$.
In particular $M_g\to C$ is a fibration and so is $Z\to C$, by the
constant-path section and the projection. This argument requires no
fibration property of $g$.

\smallskip
\noindent\emph{Recovering the exact codes and fillers.}
Over $b:\Delta[m]\to C$, an element of $Z_b$ consists of an element
of $Y_b$ and compatible elements of $E'_{b\alpha}$ for all operators
$\alpha$ with $b\alpha\in S$, subject to the pullback equation. The $Y_b$ coordinate has a code
in $\mathcal K$ since it comes from the chosen vertex fibre over the
corresponding constant simplex. The base simplex $b$ is fixed, so the
word encoding embeds these data into $\pow(W)$ without enlarging the
alphabet to include the elements of $C$. Under $b\in S$, the component
at the identity identifies $Z_b$ with $E'_b\subseteq\mathcal K$.
Lemma~\ref{lem:strictcodes} now recodes all the fibres at once. Transport
of the restrictions gives precisely the original family over $S$.
The coding formula is uniform in $b$, so transporting the family does
not entail a choice over all base simplices.

Choose a filling operation on the recoded fibration by
Lemma~\ref{lem:partial}. To solve a problem over $b$ with prescribed
part $P$, apply this operation with the larger prescribed part
$P\vee(b\in S)$. On the second disjunct prescribe the original filler
over $S$ for the problem with part $P$. The two prescriptions agree
on their overlap. The resulting operation restricts exactly to the given
one. We have obtained a map $C\to U$ extending $S\to U$, hence a filling
operation for $U$. Composition with $\pi$ gives fibrancy of
$\widetilde U$ as well.
\end{proof}

\begin{corollary}\label{cor:liftboth}
In IZF the same identities hold on $\Ca$,
\[
 \M_c\cap\W_c={}^{\pitchfork}\F_c,\qquad
 \F_c\cap\W_c=\M_c^{\pitchfork}.
\]
\end{corollary}

\begin{proof}
For $i\in\M_c\cap\W_c$ and $p\in\F_c$, Theorem~\ref{thm:lifting}
gives the lifting property of $Ti$ against $Tp$. The relative path
construction in the proof of Theorem~\ref{thm:transfer} turns this
lift into one against $p$ itself. This gives the first equality by
Section~\ref{sec:lifts}. For the second, if $p\in\F_c\cap\W_c$, then
$Tp\in\M_s^{\pitchfork}$ by Theorems~\ref{thm:relative}
and~\ref{thm:lifting}. Taking the coproduct of its boundary problems
gives an operation, so Lemma~\ref{lem:reflection} applies. The reverse
inclusion again follows from Section~\ref{sec:lifts}.
\end{proof}

\section{A criterion for existence}\label{sec:criterion}

For a fixed simplicial set $X$, call a map $i:X\to K$ with $K$ fibrant
a \emph{weak reflection} if every map $u:X\to Z$ to a fibrant object
extends along $i$. We require an extension for each $u$. There is no
chosen operation and no uniqueness condition. The gain in passing to
this formulation is that it is enough to bound the size of a possible
intermediate object.

\begin{theorem}\label{thm:criterion}
Over IZF the following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{cond:model} The classes of $\Sa$ give a model structure.
\item\label{cond:cube} The classes of $\Ca$ give a model structure.
\item\label{cond:wfs} $(\A,\F)$ is a weak factorization system on simplicial sets.
\item\label{cond:replacement} Every simplicial set admits a weak equivalence to a fibrant object of $\Sa$.
\item\label{cond:weak} Every simplicial set admits a weak reflection into the fibrant objects of $\Sa$.
\item\label{cond:bound} For each simplicial set $X$ there is a set $S$ such that
every $u:X\to Z$ with $Z$ fibrant in $\Sa$ admits data
\[
 X\xrightarrow{a}K'\xrightarrow{b} Z,\qquad
 u=ba,\qquad K'\text{ fibrant},\qquad
 \iota\in\prod_{n\in\mathbb N}\operatorname{Inj}(K'_n,S).
\]
\item\label{cond:hbound} The same bound condition holds with $u\simeq ba$
in place of $u=ba$.
\end{enumerate}
Here $K',a,b,\iota$ may depend on $Z$ and $u$, and
$\operatorname{Inj}(D,S)$ denotes the set of injections. The bound $S$
may change in passing between \ref{cond:bound} and \ref{cond:hbound}.
In either model structure the factorizations need only exist.
\end{theorem}

We prove the theorem in stages. The first part reduces factorization
to replacement, and the second reduces the bound to extension. To close
the argument, we will recover uniqueness up to homotopy by splitting
a particular endomorphism of $K$.

\subsection{From objects to arrows}

By Theorem~\ref{thm:transfer}, \ref{cond:model} and \ref{cond:cube}
are equivalent. By Theorem~\ref{thm:lifting} and the partial map
classifier, \ref{cond:model} is equivalent to \ref{cond:wfs}.
Indeed $\W$ satisfies two out of three and is closed under retracts
by its definition, and $\A^{\pitchfork}=\F$ since every open box is
in $\A$. Factoring $X\to\one$ under \ref{cond:wfs} gives both
\ref{cond:replacement} and \ref{cond:weak}.

For the converse from \ref{cond:replacement} we need stability of
$\A$ under pullback along fibrations. First pull back an open box
along a fibration $q:T\to B\times J$, writing $S\into T$ for the result.
Contract the time coordinate to the given endpoint by $\min$ or $\max$.
Lift the contraction through $q$ starting at $\id_T$, with the orientation
appropriate to the endpoint. This gives a homotopy in $T$ preserving
$S$ throughout and taking values in $S$ at the contracted end. For a
lifting problem from $S\into T$ to a fibration, start with the given map
on $S$ composed with this contracted end. Lift back along the homotopy,
prescribing its composite with the given map on $S$ throughout. Thus
$S\into T$ is in $\A$.

It follows by adjunction that the dependent product along any fibration
preserves fibrations. Indeed an open box in the base slice transposes to
the pullback just considered, since base change preserves fibrations.
Applying the same adjunction to this conclusion shows that pullback
along a fibration preserves $\A$. Lifting in slices here amounts to
lifting with the map to the base fixed.

Now let $f:X\to Y$. Apply \ref{cond:replacement} to $X$ and $Y$,
and factor each resulting arrow by the partial map classifier. The
second factors belong to $\Inj$, hence are weak equivalences and
fibrations. The first factors are then monic weak equivalences
$j_X:X\into X^+$ and $j_Y:Y\into Y^+$ with fibrant targets.
Extend $j_Y f$ along $j_X\in\A$ to $g:X^+\to Y^+$, and form
\[
 X^+\longrightarrow P=X^+\times_{g,Y^+,\ev_0}(Y^+)^J
  \xrightarrow{\ev_1}Y^+ .
\]
The first map is the constant-path section of a map in $\Inj$, hence a monic weak
equivalence. The second is a fibration by the endpoint-pair fibration
and fibrancy of $X^+$. Consequently $P'=Y\times_{Y^+}P\to P$ belongs
to $\A$, as a pullback of $j_Y$. The composite $X\to X^+\to P$ lifts
to $P'$ over $f$ because $gj_X=j_Y f$. The composite $X\to P'\to P$ is a
monic weak equivalence, so $X\to P'$ is also one. We have the required
factorization $X\to P'\to Y$ for \ref{cond:wfs}.

\subsection{From a bound to one extension map}

Given a weak reflection $X\to K$ as in \ref{cond:weak}, take
$S=\coprod_n K_n$ to obtain
\ref{cond:bound}, which implies \ref{cond:hbound}. Conversely fix $X,S$
as in \ref{cond:hbound}. Consider the set of all simplicial sets $T$
with $T_n\subseteq S$ for every $n$, equipped with an operation as in
Lemma~\ref{lem:partial} for $T\to\one$ and a map from $X$. Take the product
$K$ of these objects $T$, with its induced map $i:X\to K$. It is fibrant
by coordinatewise filling. We included \emph{all} operations in the
index set, so no choice of an operation on each factor was required.

For $u:X\to Z$ as in \ref{cond:hbound}, use the simultaneous embeddings
to transport the structure of $K'$ and one filling operation to subsets
of $S$. Projection to that factor and composition with $b$ yield
$v:K\to Z$ with $vi\simeq u$. Factor $i=dj$ with $j:X\into Q$ monic
and $d:Q\to K$ in $\Inj$. Then $Q$ is fibrant. Since $Z$ is fibrant,
the homotopy has a one-step representative. Extend it from $X$ to $Q$
by an open box with initial map $vd$. The final map extends $u$ strictly.
Thus $j$ is a weak reflection. The construction explains the simultaneous
embeddings in \ref{cond:bound}. A supplied family of surjections from
subsets of $S$ would also suffice by taking inverse images of singletons
in $\pow(S)$. If the surjections are only known to exist separately
in each degree, this argument supplies no simultaneous embedding.

\subsection{Producing a quasi-idempotent}

An ordinary categorical argument upgrades weak reflectivity by means
of weak equalizers and a splitting of an idempotent
\cite[Theorem~2.2]{cgr}. Here the equality to be split is itself a
path. We construct the extra homotopy needed for Shulman's splitting
\cite[Theorem~5.3]{shulman-idempotents} directly from the extension
property.

It remains to deduce \ref{cond:replacement} from \ref{cond:weak}.
Let $i:X\to K$ be a weak reflection. Two extensions along $i$ may well
differ. To control the ambiguity, consider the simplicial monoid
$M\subseteq K^K$ of endomorphisms fixing $i$ strictly, the fibre of
$K^K\to K^X$ over $i$. We shall construct $e\in M$ for which
$ge\simeq e$ for every $g\in M$. The compatibility of these homotopies
with multiplication will matter as much as their existence.

Let $D$ consist of $x\in K$, paths $A(g):gx\to x$ for $g\in M$, and
squares for $g,h\in M$ of the form
\[
\begin{tikzcd}[column sep=large,row sep=large]
 ghx\ar[r,"A(gh)"]\ar[d,"gA(h)"'] & x\ar[d,equal]\\
 gx\ar[r,"A(g)"']&x .
\end{tikzcd}
\]
All data carry simplicial parameters. More precisely, first pull back
$K^{M\times J}\to K^{M\times\partial J}$ along the prescribed endpoints,
then pull back restriction along
$M^2\times\partial(J^2)\into M^2\times J^2$ using the displayed boundary,
where $\partial(J^2)$ is the union of the four sides.
Both restriction maps are fibrations, so $D$ is fibrant. On $X$ take
$x=i$ and all paths and squares constant. Extend this map to $K\to D$.
Its first coordinate is $e:K\to K$ with $ei=i$. Its paths
$A(g):ge\to e$ are stationary on $X$. In particular
$H=A(e):e^2\to e$ is a path in $M$.

Compose paths from left to right, denoting composition by a dot and
using juxtaposition for composition of maps. In the fundamental groupoid
of $K^K$, the square for $g=h=e$ gives
$A(e^2)=(eH)\cdot H$. Applying $A$ to the path $H$ in $M$ gives a
second square with $A(e^2)=(He)\cdot H$. Cancelling the common last
path gives the coherence
\begin{equation}\label{eq:quasi}
                       eH=He
\end{equation}
up to homotopy relative to the endpoints.

\subsection{Splitting without countable choice}

We adapt the sequence construction of
\cite[Theorem~5.3]{shulman-idempotents}. Write
\[
 L=\{(a_n,\alpha_n)_{n\in\mathbb N}\mid a_n\in K,\quad
                        \alpha_n:e a_{n+1}\to a_n\}.
\]
This notation uses generalized elements. The simplicial set $L$ is
fibrant, being the pullback of
$(K^J)^{\mathbb N}\to(K^{\partial J})^{\mathbb N}$ along the endpoint
data on $K^{\mathbb N}$. Here exponentiation by the discrete natural
numbers preserves fibrations by the box adjunction. Define
\[
 s:L\to K,\quad s(a,\alpha)=a_0,\qquad
 r:K\to L,\quad r(x)=(ex,H(x))_{n\in\mathbb N}.
\]
Then $sr=e$. We prove $rs\simeq\id_L$.

We record how path calculations below give simultaneous witnesses.
In a fibrant simplicial set, two edges with the same endpoints are
identified when they are homotopic relative to those endpoints. This is
a one-step equivalence relation by fibrancy of the endpoint fibre.
Fill an inner two-horn for composition. Two fillings of the same horn
are homotopic relative to it, since the horn has the left lifting property
against fibrations by Lemma~\ref{lem:partial}, and the endpoint-pair map
is a fibration. A homotopy of the two short edges extends from a triangle
at one end by an open box, so composition respects the relation.
Degenerate triangles give units. For three successive edges, fill the
two consecutive triangles and a triangle for one bracketing. A
three-horn filler gives the triangle for the other bracketing with the
same long edge. The two outer two-horns supply left and right inverses,
which agree by associativity and the unit laws.

A square gives equality of the two boundary composites by its two
triangles. Conversely, given a relative homotopy between the two
composites, take their defining triangles and move the long edge in
one of them along that homotopy, holding the short edges fixed.
This is an open box with parameter $\partial\Delta[2]\into\Delta[2]$.
The resulting triangles share a diagonal and give an actual square.
All these constructions also apply with parameters. For each of the
finitely many shapes used in $K^K$ and $K^L$, one can fix the operations
by taking the coproduct of its set of lifting problems, including the
endpoint constraints. For horns one can directly use
Lemma~\ref{lem:partial}. For homotopies between fillers of a fixed horn
shape, apply the same lemma to the endpoint-pair fibration. Thus a derivation by the groupoid laws
takes witnesses for its inputs to a witness for its conclusion.
In particular a simplicial map need not preserve the chosen composite
strictly. The image triangle and the chosen triangle for the two image
edges fill the same horn, so the relative homotopy above compares
their long edges.

Regard $a_n,\alpha_n$ as projections and paths with parameter $L$.
To give a homotopy from a sequence $(b,\beta)$ to $(a,\alpha)$ we need
paths $\xi_n:b_n\to a_n$ and squares realizing
\begin{equation}\label{eq:seqsquare}
 \beta_n\cdot\xi_n=(e\xi_{n+1})\cdot\alpha_n .
\end{equation}
Use the intermediate sequence
$b_n=e^2a_{n+1}$, $\beta_n=e^2\alpha_{n+1}$. For the homotopy to the
identity take $\xi_n=H(a_{n+1})\cdot\alpha_n$. Naturality of $H$ on
the path $\alpha_{n+1}$ and \eqref{eq:quasi} give
\[
 (e^2\alpha_{n+1})\cdot H(a_{n+1})
 =H(ea_{n+2})\cdot(e\alpha_{n+1})
 =(eH(a_{n+2}))\cdot(e\alpha_{n+1}),
\]
which gives \eqref{eq:seqsquare} after appending $\alpha_n$.

For the homotopy from the same intermediate sequence to $rs$, put
\[
 \eta_0=e\alpha_0,\qquad
 \eta_{n+1}=(e\alpha_{n+1})\cdot H(a_{n+1})^{-1}\cdot\eta_n .
\]
Inductively $(eH(a_{n+1}))\cdot\eta_n=(e\eta_n)\cdot H(a_0)$.
The base case follows from \eqref{eq:quasi} and naturality as above.
For the step, apply that calculation followed by the induction hypothesis.
\begin{align*}
 (eH(a_{n+2}))\cdot\eta_{n+1}
   &= (e^2\alpha_{n+1})\cdot\eta_n\\
   &= (e^2\alpha_{n+1})\cdot(eH(a_{n+1}))^{-1}
                         \cdot(e\eta_n)\cdot H(a_0)\\
   &= (e\eta_{n+1})\cdot H(a_0).
\end{align*}
The first and last right-hand sides give exactly the square required
for $rs$. Using the fixed operations, recurse on the pair consisting of
$\eta_n$ and the witness of its inductive equation. This produces the
whole sequence of squares without an appeal to countable choice.
We conclude $rs\simeq\id_L$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:criterion}]
Put $j=ri:X\to L$. Since $sj=i$, extension along $i$ followed by
precomposition with $s$ shows that $[L,Z]\to[X,Z]$ is surjective for
$Z$ fibrant. If $u,v:L\to Z$ agree up to homotopy on $j$, form the
fibrant object
\[
               Q=K\times_{(ur,vr),Z^2} Z^J .
\]
The homotopy gives a map $X\to Q$ over $i$. Extend it to $K\to Q$ by
the weak reflection property. Projection gives $g\in M$ together with
$urg\simeq vrg$. Precompose with $e$ and use $A(g)$ to get
$ure\simeq vre$. Precomposing with $s$ gives $u\simeq v$, since
$res=(rs)^2\simeq\id_L$. Thus $j\in\W$, proving \ref{cond:replacement}.
\end{proof}

\section{Two sufficient principles and the construction by covers}
\label{sec:principles}

In a problem \eqref{eq:partial} there are finitely many horn faces and
a partial solution indexed by a truth value $P$. A formal filler must
reduce to this solution whenever $P$ holds. One way to impose the
reduction is by equality in every interpretation. We must then represent
a $P$-indexed family of equivalence classes by actual terms, possibly
after passing to a cover of $P$. Another
way is to build the reduction into the definition of each coordinate
of a filler. In this case we must recover information about the inputs
from all finite depths at once. The two methods use different principles.

For a subterminal set $P\subseteq\one$, a cover means a surjection onto $P$.
The first principle requires weakly initial sets of covers for these sets.
\begin{equation}\label{eq:WISC}
\begin{aligned}
 \wsub\quad &\text{For each $P\in\Omega$ there is a set $\mathcal B_P$ of covers of $P$}\\
 &\text{such that for every cover $D\epito P$ there is a cover}\\
 &\text{$(C\epito P)\in\mathcal B_P$ and a map $C\to D$ over $P$.}
\end{aligned}
\end{equation}
The other is the constant domain principle for the natural numbers.
For $R\in\Omega$ and $E:\mathbb N\to\Omega$ it asserts
\begin{equation}\label{eq:CD}
 \cdom\qquad
 \bigl(\forall r\in\mathbb N\ (R\vee E_r)\bigr)
 \ \Longrightarrow\
 R\vee\bigl(\forall r\in\mathbb N\ E_r\bigr).
\end{equation}

Under excluded middle both principles hold. In \eqref{eq:WISC} the
identity cover alone suffices, since $P$ is then empty or a singleton.

For fixed $f:X\to Y$, an \emph{interpretation} is a factorization
$X\to T\to Y$ equipped with a filling operation for \eqref{eq:partial}
on $T\to Y$. Morphisms are maps under $X$ and over $Y$ preserving the
specified fillers. For instance, $T=Y$ with second map $\id_Y$ is an
interpretation. This formulation is related to the use of $W$-types
with reductions in the small object argument
\cite[Theorems~3.19 and~6.11]{swan-reductions}. Here the arity that
requires a cover is just $P$.

\begin{theorem}\label{thm:sufficient}
Over IZF each of \eqref{eq:WISC} and \eqref{eq:CD} suffices for every
simplicial map to admit an initial interpretation. Consequently both
$\Sa$ and $\Ca$ carry the indicated model structures, and both standard
adjunctions are Quillen equivalences.
\end{theorem}

To see the consequence, let $X\xrightarrow{b}Z\to Y$ be initial.
The second map is in $\F$ by Lemma~\ref{lem:partial}. For a square
\[
\begin{tikzcd}
 X\arrow[r,"u"]\arrow[d,"b"'] & E\arrow[d,"q"]\\
 Z\arrow[r,"v"'] & B
\end{tikzcd}
\qquad q\in\F ,
\]
fix a filling operation on $q$. Make $Z\times_B E$ an interpretation
over $Y$ by taking $(b,u)$ on $X$, filling first in $Z$ and then in $E$
over the image under $v$ of the resulting simplex. Projection to $Z$
preserves fillers. By initiality it admits a section under $X$, since
the composite endomorphism of $Z$ must be the identity. This solves the
square and gives $b\in\A$. The claim follows by
Theorems~\ref{thm:criterion} and~\ref{thm:transfer}. The converse
part of the existence criterion makes no assertion of initiality for
objects with specified operations. We now construct
the initial interpretation in each case.

\subsection{The smallness of a partial horn}\label{sec:smallness}

Gambino and Sattler \cite[Example~9.3 and Theorems~9.8--9.9]{gs}
study lifting operations compatible with pullback of parameters.
The universal box construction in Lemma~\ref{lem:reflection} also
produces such compatibility for a given map. Our partial horn
operations have no naturality requirement. Neither description,
by itself, factors an arbitrary map. The argument for algebraic
factorization in \cite[Remark~9.4]{gs} uses finite presentability
of subobjects of representables. In IZF one can measure the force
of that hypothesis already in dimension zero.

Indeed, let $P\subseteq\one$ and order the images $F$ of finite lists
in $P$ by inclusion. They form a directed set by the empty list and
concatenation. The union of the constant simplicial sets $\disc F$
is the subobject $\disc P$ of $\Delta[0]$. If $\disc P$ is finitely
presentable, its identity factors through one inclusion $\disc F\into
\disc P$. Thus $P=F$, and the length of a list presenting $F$ decides
whether $P$ holds. The same argument applies to
\[
             J(1,0,P)=\bigcup_F J(1,0,F)
\]
by evaluation at the vertex omitted by the horn. Either finite
presentability assertion for all $P$ therefore implies excluded middle.

The constructive small object argument of van den Berg, Bourke
and Seip \cite[Theorem~20 and Corollary~21]{vbs} uses
$\omega$-smallness and applies to effective Kan fibrations. Even
factorization through one stage of an increasing sequence can fail
here. In the convergent sequence space of Section~\ref{sec:observations}
let $P_r$ be the open of integers less than $r$ and $P$ their union.
The partial horn for $P$ is the union of those for $P_r$. A local
factorization of its identity through a stage at infinity would,
after shrinking the neighbourhood to fix $r$, imply $P\subseteq P_r$
there. Every such neighbourhood contains a tail. This rules out that
smallness argument for arbitrary truth values. It leaves the existence
of factorizations open, which is why we turn to the partial input
itself.

\subsection{Terms with a cover of the partial input}

Assume \eqref{eq:WISC}. Collection over $\Omega$ puts the necessary
families of covers into one set. Indeed, collect possible witnesses with
their indices, discard any that fail the displayed condition and for
each $P$ take the union of all remaining families for $P$.

Use well-founded trees with a dimension at the root. A leaf of dimension
$m$ is labelled by $x\in X_m$. An internal node of dimension $m$ has
label
\[
  (n,k,P,y,C,\alpha),\qquad
  y\in Y_n,\quad (C\epito P)\in\mathcal B_P,\quad
  \alpha:[m]\to[n],
\]
where $n\ge 1$ and $0\le k\le n$. Its children are terms $t_j$ of
dimension $n-1$ for $0\le j\le n$, $j\ne k$, and terms $r_c$ of
dimension $n$ for $c\in C$. No compatibility is yet imposed. Restriction
along $\beta$ replaces $x$ by $x\beta$ at a leaf, and $\alpha$ by
$\alpha\beta$ at an internal root, leaving its children unchanged.

These raw terms form a set. Node addresses are finite strings of edge
labels from a fixed set. Encode the tree by the set of its addresses
and the labelling on them, and impose the shape conditions by separation.
Require every subset of nodes closed under passing from all immediate
children to their parent to contain all nodes. This is well-foundedness
in the form needed for induction. It is inherited by subtrees. For a fixed prefix and an inductive
subset of the subtree, apply induction to the predicate that
\emph{if} an address extends that prefix then its suffix belongs to
the subset. At the prefix itself use closure under all the children.
This proof does not decide equality of edge labels. Conversely,
grafting a family of such trees preserves it by induction first in the
subtrees and then at the root. In particular, the construction does
not require bounds on the heights of well-founded trees chosen in advance.

In an interpretation $T$, evaluate a term by recursion, using a subset
of $T_m$ with at most one member as the value. This allows the domain
of evaluation to be undecided. A leaf has its given image. At an
internal node require all children to have values, the $t_j$ to give
a compatible horn over the faces of $y$, and the $r_c$ to be over $y$,
to have that horn and to be pairwise equal in value. Since $C\epito P$,
the latter values descend uniquely to a partial solution on $P$.
Take the prescribed filler over $y$ and restrict it along $\alpha$.
These requirements define the graph of evaluation by separation. They
involve no test for failure.

\subsection{The quotient and its operation}

Call a term admissible if it has a value in every interpretation. For
admissible terms of the same dimension put
\[
 t\equiv t' \quad\Longleftrightarrow\quad
 \forall T\text{ an interpretation},\quad
     [\![ t]\!]_T=[\![ t']\!]_T .
\]
Here $[\![ t]\!]_T$ denotes the unique value. Both tests are
formulas of set theory. Full separation suffices even though the
interpretations form a class. Admissibility passes to each child, and
restriction preserves admissibility and commutes with evaluation.
Taking the quotient in each degree therefore gives a simplicial set
$Z$. Leaves give $X\to Z$ and evaluation in $Y$ gives $Z\to Y$.
Every evaluation is over $Y$ by tree induction, since the filler for
$\id_Y$ is unique.

For a lifting problem \eqref{eq:partial} in $Z$ choose representatives
of its finitely many horn faces. For the partial solution $h:P\to Z_n$
consider the cover
\[
 D=\{(p,t)\mid p\in P,\ t\text{ admissible of dimension } n,\
                      [t]_{\equiv}=h(p)\}\epito P .
\]
By \eqref{eq:WISC} we obtain $(C\epito P)\in\mathcal B_P$ and a map
$C\to D$. These supply the children $r_c$. Form the node with $\alpha=\id$.
In each interpretation the equations on the inputs hold by the definition
of $\equiv$, including equality of the values indexed by $C$ because
$P$ is subterminal. The new term is admissible. Its class fills the
horn and equals the specified solution under $P$, as can be checked
in every interpretation.

Changing any representatives, the cover, or the refinement map leaves
the horn and the descended partial solution unchanged in each interpretation. The specified output
in each interpretation is therefore unchanged. This proves uniqueness
of the resulting class, so unique choice gives a filling operation on
$Z\to Y$. All evaluations preserve this operation. Conversely, the class
of every internal term is the restriction along $\alpha$ of just such a
filler on its children, as follows by evaluating in all interpretations.
A morphism out of $Z$ is thus determined by induction from its values
on the leaves. This proves initiality under \eqref{eq:WISC}.

\section{What finite observations determine}\label{sec:observations}

The preceding construction took a quotient to enforce the reduction.
There is a second way to enforce it. Record how a term responds to tests
of each finite depth. We construct these observations in IZF and identify the precise
step at which we use \eqref{eq:CD}.

\subsection{Recording all substitutions}

For a simplex of dimension $m$ we store its base in $Y_m$ and, at
every depth, an observation of each of its restrictions. Define
$C^m_0=\one$ and, recursively,
\[
 D^m_r=Y_m\times\prod_{\beta:[l]\to[m]}\prod_{s\le r} C^l_s .
\]
For $H^m_r$ take the disjoint union of the following two sets of labels.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $x\in X_m$.
\item $(n,k,P,y,\alpha,(d_j)_{j\ne k},h_r)$, where $n\ge1$,
$0\le k\le n$, $P\in\Omega$, $y\in Y_n$,
$\alpha:[m]\to[n]$ lies outside $\Lambda^k[n]$,
$d_j\in D^{n-1}_r$, and $h_r:P\to D^n_r$.
\end{enumerate}
In forming the set of labels we impose no compatibility on these inputs.
Define
\[
 C^m_{r+1}=\Omega^{\pow(H^m_r)},\qquad
 D^m_\infty=Y_m\times\prod_{\beta:[l]\to[m]}
                         \prod_{s\in\mathbb N} C^l_s .
\]
Write $\tau_r$ for truncation to depth $r$. Precomposition on the
indices and restriction in $Y$ make $D_\infty$ a simplicial set over
$Y$. Write $c_r(z)$ for the depth $r$ coordinate of $z$ at the identity,
so $c_r(z\beta)$ is the coordinate at $\beta$. In particular, equality
of all truncations includes equality at every substitution.

For $x\in X_m$ let $b(x)$ have base $f(x)$ and let
$c_{r+1}(b(x)\beta)(V)$ assert that the leaf label for $x\beta$ belongs
to the test $V$. This defines a map $b:X\to D_\infty$. For a partial
horn over $y\in Y_n$ with compatible faces $a_j$ and partial solution
$h:P\to D^n_\infty$, define a filler $z$ over $y$ as follows. If
$\alpha:[m]\to[n]$ lies in the horn, use the known restriction for
$z\alpha$. Otherwise use the label
\[
 L_r=(n,k,P,y,\alpha,(\tau_r a_j)_{j\ne k},\tau_r h)
\]
and set, for $V\subseteq H^m_r$,
\begin{equation}\label{eq:finite}
 c_{r+1}(z\alpha)(V)=
 \bigl(\forall t\in P\ c_{r+1}(h(t)\alpha)(V)\bigr)
       \wedge\bigl(P\vee L_r\in V\bigr).
\end{equation}
The quantifier in the first conjunct ranges over the domain of the
partial solution. Membership of $\alpha$ in the horn is decidable and
is preserved by further restriction. The prescription thus gives a
single array with the required faces. Under $t\in P$ all its coordinates
are those of $h(t)$, including all coordinates on the missing face.

Let $Z$ be the least simplicial subset containing $bX$ and closed under
these fillers, obtained by intersection. For induction on individual
elements one can equivalently generate degreewise subsets by the leaves
and by the $z\alpha$ just constructed with $\alpha$ outside the horn.
In each generating rule for a filler, include as premises all restrictions
of each face input and of every value of $h$, including the identity
restrictions. The least such family is
automatically closed under restriction. A further substitution either
remains outside the horn, when the same rule applies, or lies in the
horn, when the desired value is a premise. This also proves the
equivalence of the two descriptions. Thus $Z\to Y$ is equipped with an
operation and $Z$ is an interpretation.

\subsection{Equality of generators and evaluation}

The full label of a generator is the leaf label or the displayed label
$L_r$ with the untruncated inputs. Its reduction proposition is $\bot$
for a leaf and $P$ for a filler restriction.

\begin{lemma}\label{lem:separate}
Assume \eqref{eq:CD}. If two generators give the same array, then
either the first reduction proposition holds, or the second holds,
or the full labels agree.
\end{lemma}

\begin{proof}
Write $P,Q$ for the reduction propositions and $L_r,L'_r$ for the labels
at depth $r$, using a fixed leaf label at all depths for a leaf. Test
the coordinate of depth $r+1$ at the identity against
\[
                 V=\{w\in H^m_r\mid P\vee Q\vee w=L_r\}.
\]
Every generated coordinate at positive depth is true on the full test
set, by induction on generation. Thus the first generator passes the
test, since $V$ is the full set under $P$ and $L_r\in V$ holds in any
case. The second generator passes as well. The leaf rule or the second
conjunct of \eqref{eq:finite} gives
\[
                         P\vee Q\vee L_r=L'_r.
\]
Apply \eqref{eq:CD} to $R=P\vee Q$. Equality of labels at every depth
implies equality of the full inputs, since the truncations record all
substitutions, including those of each partial input.
\end{proof}

We finish the proof of Theorem~\ref{thm:sufficient} under \eqref{eq:CD}
by evaluating in any interpretation $X\xrightarrow{u}T\to Y$.
In $Z\times_Y T$ take the least degreewise relation $G$ containing the
pairs $(b(x),u(x))$ and closed under the following rule. Given a
generating problem in $Z$, suppose its faces and partial solution are
paired with compatible faces and a partial solution in $T$ over the
same base. Require the pairs of all corresponding restrictions as
premises too. Form the two designated fillers $z,w$ and include
$(z\alpha,w\alpha)$ for every $\alpha$ outside the horn. As before,
$G$ is closed under restriction. When $P$ holds the output pair is
already a premise, by strict reduction in both objects.

To see that $G$ is single-valued, induct on the generation of a first
pair, comparing it with any second pair with the same first component.
For each rule, including the leaf rule, induct in turn on the generation
of the second pair. Lemma~\ref{lem:separate} gives three cases. If the first pair
reduces, the outer hypothesis applies to its premise. If the second
reduces, use the inner hypothesis. If the full labels agree, the claim
is immediate for leaves. For fillers the input pairs in $T$ agree by
the outer hypothesis, including the partial input under $P$. The same
specified operation then gives the same filler and its restrictions.

Now induct on the generation of $Z$. All inputs and their restrictions
have unique partners by induction and single-valuedness. Unique choice
forms the corresponding families in $T$, including the function on
$P$. They are compatible by closure under restriction and single-valuedness.
The rule therefore supplies a partner for the output. This proves
totality. The resulting map $Z\to T$ preserves fillers by the rule for
$\alpha=\id$ and is unique by generation. This proves initiality and
completes the second construction.

\subsection{A logical cost of separating the generators}

There is a reason for keeping the disjunction under the depth quantifier
until the last step of Lemma~\ref{lem:separate}. Even for the terminal
map, moving it outside has a logical consequence.

\begin{proposition}\label{prop:lpo}
Over IZF the conclusion of Lemma~\ref{lem:separate} for the construction
with $X=Y=\one$ implies the limited principle of omniscience, namely that
every binary sequence either has an entry equal to $1$ or is identically zero.
\end{proposition}

\begin{proof}
Let $a$ be the image under $b$ of the unique vertex of $X$, and let $d$
be its degenerate edge. For a loop $u$
at $a$, fill the inner two-horn with consecutive edges $u,d$ and
$P=\bot$ by \eqref{eq:finite}, and write $F(u)$ for its missing edge.
Consider the pairs
\[
                 u_n=F^n(d),\qquad v_n=F^{n+1}(d).
\]
They satisfy $\tau_n u_n=\tau_n v_n$ but $u_n\ne v_n$. For the first
assertion start with the unique depth-zero data over the point. Each
restriction of the missing edge to a vertex is prescribed at $a$.
At a surjective substitution into that edge the next observation reads
only the preceding truncation of the inputs. This gives the assertion
by induction, since a nonsurjective substitution factors through a
vertex. For the inequality, the test consisting of the single label
at each depth recovers that label when $P=\bot$. Thus $F$ is injective
and the leaf label for $d$ distinguishes it from every $F(u)$.

Let $\varepsilon$ be a binary sequence and set
$P=(\exists n\ \varepsilon_n=1)$. Under $P$ there is a unique least
such $n$ by finite search up to any witness. This defines two partial
loops $h,h'$ on $P$ by taking $u_n,v_n$ there. Fill the two horns $\Lambda^0[1]$
starting at $a$, with the same proposition $P$ and these partial loops,
and denote their final vertices by $x,x'$.

Fix $r$. If a $1$ occurs among the entries indexed by $i<r$, then $P$ holds and both vertices reduce to $a$. Otherwise, under
$P$ the first $1$ has index at least $r$, so $\tau_r h=\tau_r h'$.
In \eqref{eq:finite} for the final vertices and all their substitutions,
the first conjunct agrees because the partial loops have the same
endpoint. The second agrees by equality of the truncated labels. This
finite decision proves equality at depth $r+1$ in either case. Hence
$x=x'$. Separation gives $P$ or equality of the full labels. In the
latter case $h=h'$, which under $P$ would contradict $u_n\ne v_n$
at the first $1$. In this case $\neg P$ and every entry is zero.
\end{proof}

For a concrete failure, use the sheaf semantics of IZF
\cite[\S~3]{streicher} on the convergent sequence
$S=\mathbb N\cup\{\infty\}$. Each integer is isolated and the neighbourhoods
of $\infty$ contain a tail. Let $\varepsilon_n$ be the characteristic
function of the clopen singleton $\{n\}$. The proposition $P$ is the
open set $\mathbb N$. No neighbourhood of $\infty$ forces either $P$ or
$h=h'$ in the preceding construction. Indeed at every integer $n$ the
partial loops are $u_n$ and $v_n$. The resulting vertices agree globally,
so the stated disjunction fails. In the same space the opens
$E_r=\{\infty\}\cup\{n\mid n\ge r\}$ satisfy $P\vee E_r$ for each $r$,
while the interior of their intersection is empty. This also witnesses
failure of \eqref{eq:CD}. The example concerns separation by the finite
observations used here. It gives no obstruction to the existence of
a weak reflection by another construction.

\section{A separation on five worlds}\label{sec:frame}

A failure of one adjunction might leave room for a different comparison.
We now distinguish the homotopy categories by a property expressible
without reference to a functor. An object is subterminal if it receives
at most one map from every object. We count its isomorphism class only
once.

\begin{theorem}\label{thm:frame}
Use a classical metatheory and the presheaf interpretation of IZF on
the following frame, with information increasing upwards. At the root,
the numbers of subterminal isomorphism classes are as indicated.
\[
\begin{tikzcd}[column sep=1.25em,row sep=.7em]
 &d&\\
 &c\arrow[u]&\\
 p\arrow[ur]&&q\arrow[ul]\\
 &o\arrow[ul]\arrow[ur]&
\end{tikzcd}
\qquad\qquad
\begin{array}{l|c}
 \text{external category at }o&\text{number}\\ \hline
 \Ho(\Ca)\simeq\Ho(\Sa)&7\\
 \Ho(\Ss)&9\\
 \text{fibrant objects of }\Cd\text{ modulo homotopy}&\ge\aleph_0
\end{array}
\]
The first two rows are homotopy categories of model structures in this
interpretation. The third row makes sense without a model structure.
If one exists with the indicated cofibrations and fibrations, this row
computes its homotopy category. No internal finite zigzag of
Quillen equivalences between different rows is witnessed at the root.
\end{theorem}

\subsection{What is seen at the root}

We use Scott's interpretation as in \cite[\S2]{streicher}. A set is
represented by a covariant diagram of sets on the frame. To see
explicitly how to represent a diagram $F$, put $W=\coprod_t F(t)$.
Code $x\in F(w)$ by the internal subset of the constant set $\check W$
having members at $v\ge w$
\[
       \{(t,z)\mid t\le v,\ F(t\le v)z=F(w\le v)x\}.
\]
Membership persists. The pair $(w,x)$ at $w$ separates distinct
elements, and restriction yields the code for the transported element.
The image inside the power object represents the diagram. Graphs
represent natural maps, and adding degree labels gives the corresponding
description for presheaves of cubes or simplices. A witness at $o$
therefore gives a compatible family over the whole frame. This applies
in particular to homotopies.

At any world $w$ forcing $\forall n\,(R\vee E_n)$, either $w$ forces
$R$, or $w$ forces every $E_n$, by the disjunction clause at $w$.
This case distinction takes place externally. Persistence and the
constant natural numbers diagram give $\forall n\, E_n$ at $w$ in
the second case. Thus \eqref{eq:CD} holds, and
Theorems~\ref{thm:sufficient} and \ref{thm:transfer} give the first
row's model structures. The top world $d$ also ensures weak excluded
middle $\neg P\vee\neg\neg P$. With external choice the interpretation
validates dependent choice as well. For a total relation at a world,
recursively take successors there and transport the entire sequence to
its future worlds.

An internal model structure witnessed at $o$ yields the ordinary finite
limits, colimits, factorizations and lifts for its objects and maps at
$o$. The criterion for a Quillen equivalence on cofibrant and fibrant
objects also passes to $o$. Thus each arrow in an internally given
finite zigzag induces an equivalence of the external homotopy categories
there. For large categories this is a metatheoretic assertion for each
specified finite diagram of definable categories and functors.
Equivalently one can fix size levels throughout. In particular the numbers in the table are external counts.

For a cofibrant fibrant $X$, subterminality amounts to a homotopy
$h$ from the first projection $X\times X\to X$ to the second.
Indeed, equality of these projections is necessary, and precomposition
by a pair of maps proves sufficiency. In $\Ss$ use closure of cofibrant
objects under finite products \cite[Lemma 1.4.7]{gss}. In both cubical cases every object is cofibrant. The inclusion of the
two ends of the cylinder is levelwise decidable, since constancy of a
time coordinate can be tested on the finite cube. A box with three
sides of a square prescribed again makes homotopy an equivalence
relation, including for decidable parameters.

\subsection{Supports and the first meeting of two branches}

Let $V$ be the vertex diagram of $X$. Its support is the upset
$D=\{w\mid V(w)\ne\varnothing\}$. Each upset gives a discrete
subterminal object with one element on the upset and none off it.
These objects are fibrant, since the starting end already specifies the
extension. Principal upsets as sources distinguish them. The seven
possibilities are
\[
 \varnothing,\quad \uparrow d,\quad \uparrow c,\quad
 \uparrow p,\quad \uparrow q,\quad D_*=\{p,q,c,d\},\quad \uparrow o .
\]

In $\Ca$ there is a map $X\to\disc D$. A map back is immediate if $D$
is empty or has a least element. For $D_*$ choose vertices $x,y$ at
$p,q$. On $\uparrow c$ their images are joined by $h(x,y,-)$.
Use $\uparrow c\into\uparrow p$ as a box parameter, starting from
$x$. The resulting endpoint on $\uparrow p$ agrees strictly with $y$
on the intersection. Gluing gives a map $\disc D_*\to X$. Since both
objects are subterminal the maps are inverse. This gives seven classes.

For $\Ss$ form $\jet(V)_n=V^{n+1}$. A map into $\jet(V)$ is determined
freely by a function on vertices. This gives Kan fillers and a homotopy
between any two maps, so $\jet(V)$ is subterminal in the homotopy
category, as one sees by replacing the source by a cofibrant object.
For $X$ cofibrant, fibrant and subterminal, the vertex map
$X\to\jet(V)$ admits a simultaneous boundary operation. In degree zero
take the specified vertex. For a positive-dimensional boundary $a$
start with the constant simplex at $a(0)$ and extend the boundary
homotopy $h(a(0),a,-)$ by the finite prism construction. The endpoint
has all the specified vertices. Thus this map is a trivial fibration.

A morphism from $\jet(V)$ to $\jet(W)$ in $\Ho(\Ss)$ exists exactly
when a diagram map $V\to W$ exists. For necessity, the degree-zero
boundary operation of a cofibrant replacement
$Q\jet(V)\to\jet(V)$ gives a diagram section on vertices. Compose it
with the vertex map of a representative $Q\jet(V)\to\jet(W)$.
Sufficiency follows by applying $\jet$. Hence we count vertex diagrams
up to existence of maps in both directions.

Only $D_*$ can give more than one class. The images of $V(p),V(q)$
may first meet at $c$, first meet at $d$, or remain disjoint. In the
first case the diagram is equivalent in this sense to $D_*$. In the
other two cases the representatives have sizes $1,1,2,1$ and $1,1,2,2$
at $p,q,c,d$ respectively. The two branches have different images
at $c$ and the final arrow is the collapse or the identity. To map
from a representative, choose vertices meeting at the specified stage,
or arbitrary vertices if they never meet. In the reverse direction use
a binary function at the last stage before meeting to separate the two
images, and pull it back. This is an external construction in classical
logic. A meeting is preserved under any diagram map. Thus the three
classes are distinct and the total is $6+3=9$.

\subsection{A mark in every dimension}

Fix the diagram $V$ of sizes $1,1,2,1$ just used, empty at $o$.
For each $n\ge1$ let $b_0<\cdots<b_n$ be the chain in $B_n$ obtained
by switching on coordinates in order. Define a cubical set $A_n$ by
giving an $m$-cube as
\[
    x:B_m\to V,\qquad \lambda:\pos(B_n,B_m)\to\{0,1\},
\]
with both entries restricted by precomposition. A constant probe has
mark zero, and we require
\begin{equation}\label{eq:adjacent}
 \lambda(g)=0\quad\Longrightarrow\quad
        \exists j<n\quad x(gb_j)=x(gb_{j+1}).
\end{equation}
The vertex diagram is $V$. A map into $A_n$ amounts to a function on
vertices and marks on $n$-cubes satisfying this condition and vanishing
on constant cubes.

For a decidable box, copy the initial vertex at every unspecified
opposite vertex. Keep all given marks. On an unspecified $(k,t)$ use
one if time varies, or if time is the opposite end and $k$ has a vertex
on the side. In the latter case $k$ cannot be constant. Otherwise copy
the initial mark, since all vertices were copied. These tests commute
with passage to future worlds, proving fibrancy. On
$A_n\times A_n\times I$ prescribe the projections at the two ends and
put one on every $n$-cube with nonconstant time. This defines a homotopy
between the projections, so $A_n$ is subterminal.

Suppose $1\le k<n$ and there were a map $A_n\to A_k$ at $o$.
Its vertex function at $c$ must be the identity because it commutes
with the two incoming singletons. At $c$ take a $k$-cube of $A_n$
with
\[
             x(v)=\sum_i v_i\bmod 2,\qquad \lambda(g)=0
                    \quad\text{for every }g:B_n\to B_k .
\]
The image of the chosen chain under $g$ increases strictly at most
$k$ times, proving \eqref{eq:adjacent}. At $d$ the vertices coalesce
and the cube becomes constant. But its proposed image in $A_k$ at $c$
changes parity at every step of the chosen chain in $B_k$. Its mark at
the identity must be one and remains one at $d$. This contradicts
preservation of constant cubes. There is no such map, even modulo
homotopy. This proves Theorem~\ref{thm:frame}.

The difference between seven and nine comes from a single extension
across $\uparrow c\into\uparrow p$. In the decidable cubical case the
dimension of the probe retains still more information. These distinctions
rule out a witness for the proposed equivalence at $o$. They do not
force its negation there. At $d$ the logic is classical and the
comparisons of Corollary~\ref{cor:quillen} hold.

\begingroup
\small
\pdfbookmark[1]{References}{bibsection}

\endgroup
\end{document}